\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}

\numberwithin{equation}{section}
\hypersetup{pdftitle={Contractive projections of finite codimension in almost transitive Banach spaces},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}

\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\spn}{span}
\newcommand{\U}{\mathcal U}
\newcommand{\Q}{\mathcal Q}
\newcommand{\R}{\mathbb R}
\newcommand{\N}{\mathbb N}

\begin{document}

\title[Contractive projections in almost transitive spaces]{Contractive projections of finite codimension in almost transitive Banach spaces}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{December 25, 2026}
\thanks{\textbf{AI disclosure.} This paper, including all proofs, was generated entirely by AI under the contributor's supervision.
OpenAI Codex was used for research, writing and proof review, and Anthropic Claude for revisions.}

\begin{abstract}
    We prove that a reflexive almost transitive Banach space is linearly isometric to a Hilbert space if it admits a contractive projection onto a proper subspace of finite codimension.
    It suffices to have a sequence of projections whose norms tend to one and whose kernels have positive, uniformly bounded finite dimensions.
    For separable transitive spaces the assumption of reflexivity can be omitted.
    The main step is to deduce Kalton's property $(M)$ from the existence of the projection.
    We do this by bounding the dimension of a common fixed space of contractions in an ultrapower and applying a maximum argument on a finite-dimensional sphere.
\end{abstract}

\maketitle

\section{Introduction}

Let $G_X$ be the group of surjective linear isometries of a Banach space $X$ with closed unit ball $B_X$ and unit sphere $S_X$.
The norm is \emph{transitive} if $G_X x=S_X$ for every $x\in S_X$, and \emph{almost transitive} if each such orbit is dense in $S_X$.
Mazur's rotation problem asks whether every separable transitive Banach space is linearly isometric to a Hilbert space (see the survey \cite{CFR}).

Randrianantoanina \cite[Theorem~2.7]{Ra} proved that a real almost transitive space of dimension at least three is a Hilbert space if it admits a norm-one projection onto a hyperplane.
Talponen \cite[Theorem~2.3]{Ta} obtained the same conclusion for asymptotically transitive spaces admitting projections onto hyperplanes with norms arbitrarily close to one.
Cabello S\'anchez \cite[Problem~5.5]{CFR} asked whether a norm-one projection onto a subspace of finite codimension greater than one suffices under almost transitivity.
We answer this question for reflexive real and complex Banach spaces.
The Hilbert space conclusion always refers to the given norm.
All operators are bounded and linear, and a contraction is an operator of norm at most one.

Recall that $X$ has \emph{property $(M)$} of Kalton if
\begin{equation}\label{M}
    \limsup_n\|x+z_n\|=\limsup_n\|y+z_n\|
\end{equation}
whenever $\|x\|=\|y\|$ and $(z_n)$ is a weakly null sequence in $X$.

Our main result connects the projection problem with $(M)$.

\begin{theorem}\label{mainP}
    Let $X$ be a reflexive almost transitive Banach space.
    If $X$ admits a projection $P$ of norm one with
    $$
        0<\dim\ker P<\infty,
    $$
    then $X$ has property $(M)$ and is linearly isometric to a Hilbert space.
\end{theorem}

The conclusion still holds for a sequence of projections whose norms tend to one, provided the dimensions of their kernels are positive and bounded by a fixed integer (Corollary~\ref{variants}).
By averaging powers, the projection hypothesis of Theorem~\ref{mainP} is equivalent in infinite dimension to the existence of a contraction $A$ with $0<\rank(I-A)<\infty$ (Lemma~\ref{average}).

Xiang \cite[Theorem~1.1 and Corollary~1.2]{XiAT} treats infinite-dimensional real almost transitive spaces with a stable norm, allowing any nonidentity contraction $A$ with $I-A$ compact.
Here stability means that the two iterated limits of $\|x_i+y_j\|$ agree whenever both exist for bounded sequences $(x_i)$ and $(y_j)$.
Theorem~\ref{mainP} requires no stability assumption.
For a surjective isometry $A$ with $0<\rank(I-A)<\infty$, the preprint submitted by Tanaka \cite[Theorem~1.1 and Corollary~1.2]{Tanaka} gives the Hilbert space conclusion even under convex transitivity.
This answers the question recorded in \cite[Problem~8.9]{FR} and \cite[Problem~5.4]{CFR}.
For a contractive projection $P$ the involution $2P-I$ need not be an isometry, so the projection problem is distinct (see also \cite[Remark~1.6]{Tanaka}).

The following criterion answers part of Question~5.13 of \cite{CFR}.
Xiang \cite[Theorem~1.1 and Corollary~2.1]{XiM} proved it for real spaces.

\begin{theorem}\label{mainM}
    Let $X$ be an almost transitive Banach space with property $(M)$.
    If $X$ is reflexive, or more generally if $X$ contains no isomorphic copy of $\ell_1$, then $X$ is a Hilbert space.
\end{theorem}

We give a different proof of the reflexive case, using the same Euclidean subspaces of an ultrapower as in the proof of Theorem~\ref{mainP}.
Xiang obtains an isometric reflection from two noncommuting projections.
We use two orthogonal directions and their bisector to prove symmetry of the duality map.
For other restrictions on the asymptotic structure of almost transitive spaces see Dilworth and Randrianantoanina \cite{DR}.

For separable spaces we can dispense with reflexivity under an additional assumption on the adjoint action.
By almost transitivity of the adjoint action we mean that
\begin{equation}\label{adjAT}
    \overline{\{U^*f:U\in G_X\}}^{\|\cdot\|}=S_{X^*}
    \qquad(f\in S_{X^*}).
\end{equation}

\begin{theorem}\label{mainD}
    Let $X$ be a separable almost transitive Banach space satisfying \eqref{adjAT}.
    Suppose that $X$ admits a sequence of projections $P_n$ with $\|P_n\|\to1$ and
    $$
        1\le\dim\ker P_n\le k\qquad(n\in\N)
    $$
    for some integer $k$.
    Then $X$ is a Hilbert space.
    In particular, this holds for every separable transitive space admitting such a sequence.
\end{theorem}

Taking $P_n=P$ gives the assertion for a single norm-one projection with a nonzero finite-dimensional kernel.

To prove Theorem~\ref{mainP} we consider contractions $Q$ on an ultrapower $Y$ of $X$ with $\rank(I-Q)\le k$ for a suitable integer $k$.
For a unit vector $\xi$ let $E(\xi)$ be the common fixed space of those $Q$ that fix $\xi$.
The key estimate is $\dim E(\xi)\le k$.
We prove it in Sections~\ref{sec:inter} and~\ref{sec:frame} by comparing projections associated with different directions in a Euclidean subspace of dimension $k+2$.
In Section~\ref{sec:sphere} this estimate allows us to maximize a function on a finite-dimensional sphere and deduce $(M)$.
Section~\ref{sec:dual} gives a criterion for reflexivity which yields Theorem~\ref{mainD}.

\section{Preliminaries}\label{sec:prelim}

We work over the reals.
Indeed, almost transitivity and transitivity pass to the underlying real space, and the weakly null sequences are unchanged.
The map $f\mapsto\operatorname{Re}f$ identifies the complex dual, regarded as a real space, isometrically with the real dual and intertwines the adjoint actions.
Finite ranks and dimensions of finite-dimensional kernels are doubled.
Once the parallelogram identity is established, complex polarization gives the desired inner product.
We deal with the scalar field in the assumption concerning $\ell_1$ at the end of Section~\ref{sec:M}.

In finite dimensions the isometry group is compact and almost transitivity implies transitivity.
Averaging any inner product over the group with respect to normalized Haar measure gives an invariant inner product.
Its norm is constant on $S_X$ and hence proportional to the original norm.
We may therefore suppose that $X$ is infinite-dimensional.

\begin{lemma}\label{reduction}
    Let $X$ be infinite-dimensional and almost transitive and let $A$ be a bounded linear operator on $X$.
    Every separable subset of $X$ is contained in a closed separable infinite-dimensional subspace invariant under $A$ and almost transitive in the induced norm.
\end{lemma}

\begin{proof}
    Start with a closed separable infinite-dimensional subspace $X_1$ containing the given set and put $G_0=\{I\}$.
    Having chosen $X_n$, take a countable dense subset of $S_{X_n}$.
    For each ordered pair of its members and each $m\in\N$, choose an isometry in $G_X$ taking the first within $1/m$ of the second.
    Let $G_n$ be the countable group generated by these isometries and $G_{n-1}$.
    Let $X_{n+1}$ be the closed linear span of $AX_n$ and all $U X_n$ with $U\in G_n$.
    The closure of $\bigcup_n X_n$ is invariant under $A$ and under the group $\bigcup_n G_n$, including the inverse of each of its members.
    The restrictions of the latter group have dense orbits on the unit sphere by construction.
\end{proof}

We use the following facts about the geometry of almost transitive spaces.
An almost transitive Asplund space, in particular an almost transitive reflexive space, is superreflexive by \cite[Theorem~1 and p.~633]{BR}.
By Finet's result recalled in \cite[p.~629]{BR}, the given norm of an almost transitive superreflexive space is uniformly convex and uniformly smooth.
By \cite[Theorem~1]{BR}, an almost transitive nonreflexive space has an extremely rough norm.
Here one uses that almost transitivity implies convex transitivity, that is, the closed convex hull of each unit orbit is the unit ball.
See also \cite[Sections~2 and~5]{CFR}.

For a uniformly convex and uniformly smooth space $E$ we write
$$
    J_E=D\bigl(\tfrac12\|\cdot\|^2\bigr)\colon E\to E^*.
$$
Thus $\|J_E(x)\|=\|x\|$ and $J_E(x)(x)=\|x\|^2$.
The map $J_E$ is a homogeneous bijection, by smoothness, strict convexity and reflexivity.
For a surjective linear isometry $U$ we have
\begin{equation}\label{equivJ}
    J_E(Ux)=(U^{-1})^*J_E(x).
\end{equation}
For any linear contraction $C$ on $E$,
\begin{equation}\label{fixJ}
    Cx=x\quad\Longleftrightarrow\quad C^*J_E(x)=J_E(x).
\end{equation}
The forward implication follows from uniqueness of the norming functional, and the reverse implication from uniqueness of the point in $\|x\|B_E$ at which $J_E(x)$ takes the value $\|x\|^2$.

Let $X$ be reflexive and almost transitive, and fix a free ultrafilter $\U$ on $\N$.
We use the ultrapower $Y=X^{\U}$, the quotient of the space of bounded sequences in $X$ by the subspace of those for which $\lim_{\U}\|x_n\|=0$.
We write
$$
    \|[(x_n)]\|=\lim_{\U}\|x_n\|,\qquad
    jx=[(x,x,\ldots)],\qquad \pi[(x_n)]=w\text{-}\lim_{\U}x_n .
$$
The weak limit along $\U$ exists by weak compactness of bounded closed balls.
The maps $j$ and $\pi$ are contractions, $\pi j=I$, and $R=j\pi$ is a contractive projection onto $jX$.
The inequalities defining uniform convexity and uniform smoothness pass to the ultrapower by taking ultralimits, using unit representatives for unit vectors.
In particular $Y$ is reflexive.
Since $j$ is an isometry, differentiation gives $j^*J_Y(jx)=J_X(x)$.

A uniformly bounded sequence $(A_n)$ of operators on $X$ induces the operator $[(A_n)]$ on $Y$ acting coordinatewise.
We denote the constant extension of $A$ by $\widehat A$.
The group
$$
    \Gamma=\{[(U_n)]:U_n\in G_X\}
$$
acts transitively on $S_Y$.
Given two unit vectors, take unit representatives and choose $U_n$ to bring their $n$th coordinates within $1/n$ of one another.

We record a simple observation about averages.

\begin{lemma}\label{average}
    Let $X$ be any Banach space.
    If $A$ is a linear contraction on $X$ and $D=I-A$ has finite rank, then
    $$
        X=\ker D\oplus DX.
    $$
    The averages $n^{-1}\sum_{j=0}^{n-1}A^j$ converge pointwise in norm to the contractive projection onto $\ker D$ with kernel $DX$.
\end{lemma}

\begin{proof}
    If $Dy=x\in\ker D$, then $A^ny=y-nx$, so $x=0$.
    Thus $\ker D\cap DX=\{0\}$, and the decomposition follows since $\dim DX$ is the codimension of $\ker D$.
    The averages fix $\ker D$ pointwise and take $Dy$ to $(y-A^ny)/n$, which tends to zero.
\end{proof}

We now construct the Euclidean subspaces used in Theorems~\ref{mainP} and~\ref{mainM}.
On a single such subspace we shall realize every orthogonal projection onto a line as the restriction of a conjugate of $R$.

\begin{lemma}\label{frame}
    Suppose that $X$ is separable, infinite-dimensional, reflexive and almost transitive.
    Given $m\ge2$ and $a\in S_X$, there is an $m$-dimensional Euclidean subspace $H$ of $Y$ such that for each $h\in S_H$ there exists $T_h\in\Gamma$ satisfying
    \begin{equation}\label{frameidentity}
        T_h h=ja,\qquad R_h t=\langle h,t\rangle h\quad(t\in H),
        \qquad R_h=T_h^{-1}RT_h .
    \end{equation}
\end{lemma}

\begin{proof}
    Fix a dense sequence $(f_i)$ in $B_{X^*}$, which exists by separability and reflexivity.
    We first impose finitely many conditions on the directions and the test functionals.
    For $n\ge1$ put $\epsilon=1/n$, take a finite $\epsilon$-net $B$ in $S_{\ell_2^m}$ and set $C=\{f_1,\ldots,f_n\}$.
    Choose $N\ge m$ so large that
    $$
        |B|\,|C|\,\frac{m-1}{N-1}(1+\epsilon)^2<\epsilon^2 .
    $$
    By Dvoretzky's theorem (see \cite[p.~421]{CFR}) there is a linear map $\Lambda\colon\ell_2^N\to X$ with
    $$
        \|s\|_2\le\|\Lambda s\|\le(1+\epsilon)\|s\|_2 .
    $$
    For each $s\in S_{\ell_2^N}$, almost transitivity applied to $\Lambda s/\|\Lambda s\|$ gives $U(s)\in G_X$ with $\|U(s)\Lambda s-a\|<2\epsilon$.
    The choice can be made Borel by taking a finite subcover of the open sets given by this inequality for fixed isometries and choosing the first suitable one.

    Identify $\ell_2^m$ with the first $m$ coordinates in $\ell_2^N$ and let $O$ have normalized Haar distribution on the orthogonal group of $\ell_2^N$.
    For $h\in B$, $f\in C$ and $M_h=h^\perp\cap\ell_2^m$ we have
    $$
        \mathbb E\,\big\|(fU(Oh)\Lambda O)|_{M_h}\big\|^2
        \le\frac{m-1}{N-1}(1+\epsilon)^2 .
    $$
    Indeed, extend an orthonormal basis of $M_h$ to one of $h^\perp$ in $\ell_2^N$.
    The squared values of $fU(Oh)\Lambda O$ on these $N-1$ vectors have equal expectations by right invariance under permutations fixing $h$, since $U(Oh)$ depends only on $Oh$.
    Their sum is at most $(1+\epsilon)^2$ by Bessel's inequality, and the first $m-1$ terms give the squared norm in the estimate.
    By the choice of $N$ the sum of the expectations over $B\times C$ is less than $\epsilon^2$.
    We may therefore choose $O$ so that all the restriction norms are less than $\epsilon$.

    Write $B_n=B$, $L_n=\Lambda O|_{\ell_2^m}$ and $U_{h,n}=U(Oh)$ for this choice, with $h\in B_n$.
    The map $Lt=[(L_nt)]$ is an isometry onto a subspace $H$ of $Y$.
    For $h=Ls\in S_H$ take $s_n\in B_n$ within $1/n$ of $s$ and put $T_h=[(U_{s_n,n})]$.
    Then $T_h h=ja$ since $\|U_{s_n,n}L_ns-a\|\le (1+1/n)/n+2/n$.
    For a unit vector $t\perp s$, its component along $s_n$ has norm at most $1/n$.
    Thus $|f(U_{s_n,n}L_nt)|\le (1+1/n)/n+1/n$ for the first $n$ test functionals.
    By density and the uniform bound on $\|L_n\|$ we have $\pi T_hLt=0$.
    This proves \eqref{frameidentity} by decomposing an arbitrary vector along $s$ and $s^\perp$.
    The subspace $H$ is common to all directions, and we need no continuity of $h\mapsto T_h$.
\end{proof}

\section{Property \texorpdfstring{$(M)$}{(M)} and symmetry of the duality map}\label{sec:M}

We first prove Theorem~\ref{mainM} for reflexive spaces.
By Lemma~\ref{reduction} with $A=I$ we may assume that $X$ is separable.
Indeed, property $(M)$ passes to closed subspaces, and it suffices to prove the parallelogram identity on a subspace containing any two prescribed vectors.

In this setting property $(M)$ implies
\begin{equation}\label{radial}
    \|jx+z\|=\|jy+z\|\qquad(\|x\|=\|y\|,\ z\in\ker\pi).
\end{equation}
Indeed, for $z=[(z_n)]\in\ker\pi$ the triples $(z_n,\|x+z_n\|,\|y+z_n\|)$ converge along $\U$ to $(0,\|jx+z\|,\|jy+z\|)$, with the weak topology in the first coordinate.
Since $X^*$ is separable, this topology is metrizable on bounded sets.
As $\U$ is free, a subsequence has the same limit and \eqref{M} gives \eqref{radial}.
Conversely, if the two upper limits in \eqref{M} differ, pass to a subsequence realizing the larger one and then to a further subsequence on which the other norm converges.
The class of this subsequence of $(z_n)$ belongs to $\ker\pi$ and contradicts \eqref{radial}.
Thus \eqref{radial} for one fixed free ultrafilter suffices for $(M)$.

Under \eqref{radial} every conjugate $D=T^{-1}RT$ with $T\in\Gamma$ satisfies
\begin{equation}\label{radialD}
    \|x+z\|=\|y+z\|\qquad
    (x,y\in DY,\ \|x\|=\|y\|,\ z\in\ker D).
\end{equation}
In particular $2D-I$ is an isometry, since $\|x-z\|=\|-x+z\|=\|x+z\|$ for $x\in DY$ and $z\in\ker D$.
We shall use \eqref{radialD} for three directions in the plane of Lemma~\ref{frame}, namely the two coordinate axes and their bisector.

\begin{lemma}\label{symmetry}
    Suppose that $D$ is a projection satisfying \eqref{radialD} and that $J_Y$ is linear on a two-dimensional subspace $V$ of $Y$.
    Then
    $$
        J_Y(x)(Dy)=J_Y(y)(Dx)\qquad(x,y\in V).
    $$
\end{lemma}

\begin{proof}
    Put $b(x,y)=J_Y(x)(Dy)$, a bilinear form on $V$.
    It suffices to find a basis $x,y$ with $b(x,y)=b(y,x)=0$.
    If $0\ne x\in V\cap\ker D$, take $y\in V$ independent of $x$.
    Then $b(y,x)=0$, and differentiating the even function $t\mapsto\|x+tDy\|^2$ at zero gives $b(x,y)=0$.

    Otherwise maximize $b(x,x)$ on the unit circle of the norm $\|D\cdot\|$ on $V$.
    At a maximum $x$ choose $0\ne y\in V$ with $J_Y(Dx)(Dy)=0$.
    Then $y$ is independent of $x$ and is the velocity at zero of the curve $(x+ty)/\|D(x+ty)\|$ on the circle.
    The function $z\mapsto\|Dz+(I-D)x\|^2$ is constant on this circle by \eqref{radialD}.
    Differentiating $b(z,z)$ and this last function along the curve gives $b(x,y)+b(y,x)=0$ and $2b(x,y)=0$, respectively.
\end{proof}

\begin{proof}[Reflexive case of Theorem~\ref{mainM}]
    Fix $a\in S_X$ and apply Lemma~\ref{frame} with $m=2$.
    Choose an orthonormal basis $u,v$ of the resulting plane $H$ and put
    $$
        P=R_u,\qquad Q=R_v,\qquad D=R_{(u+v)/\sqrt2}.
    $$
    Write $J=J_Y$.
    Since $v\in\ker P$, \eqref{radialD} gives
    $$
        \|w+sv\|^2=\big\|\|w\|u+sv\big\|^2=\|w\|^2+s^2
        \qquad(w\in PY,\ s\in\R).
    $$
    Differentiating along $PY$ gives $P^*J(w+sv)=P^*J(w)=J(w)$ by \eqref{fixJ}.
    For $\xi=ru+sv$, the isometries $2P-I$ and $2Q-I$ take $\xi$ to opposite vectors.
    Since both are involutions, \eqref{equivJ} gives
    $$
        (2P^*-I)J(\xi)=-(2Q^*-I)J(\xi).
    $$
    Using the derivative formula for $P$ and its analogue for $Q$, we obtain
    $$
        J(\xi)=(P^*+Q^*)J(\xi)=rJ(u)+sJ(v).
    $$
    On $\ker P$ the functional $J(w+sv)$ agrees with $J(\|w\|u+sv)$ by differentiating \eqref{radialD} in the kernel variable.
    Since $J(u)$ and $J(w)$ vanish there and $P^*J(v)=0$, we obtain
    \begin{equation}\label{linearJ}
        J(w+sv)=J(w)+sJ(v)\qquad(w\in PY,\ s\in\R).
    \end{equation}

    Thus $J$ is linear on $\spn\{w,v\}$ for every $0\ne w\in PY$.
    As $J(w)(v)=J(v)(w)=0$ and $2D-I$ interchanges $u$ and $v$, Lemma~\ref{symmetry} and \eqref{equivJ} give
    $$
        J(w)(u)=2J(w)(Dv)=2J(v)(Dw)=J(u)(w).
    $$
    The isometry $T_u$ takes $PY$ onto $jX$ and $u$ to $ja$ by \eqref{frameidentity}.
    Thus $J_X(x)(a)=J_X(a)(x)$ for every $x\in X$ and every $a\in S_X$.
    By homogeneity $(x,y)\mapsto J_X(x)(y)$ is symmetric, hence bilinear, and induces the given norm.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{mainM}]
    Suppose first that $X$ is real and contains no isomorphic copy of $\ell_1$.
    Every closed separable subspace has property $(M)$ and contains no copy of $\ell_1$.
    By Kalton and Werner \cite[Lemma~2.5]{KW} its dual is separable.
    Thus $X$ is Asplund and hence superreflexive by \cite[Theorem~1]{BR}.
    The preceding proof applies.

    To apply the real case to $X_\R$, suppose that $X$ contains no complex copy of $\ell_1$ but $X_\R$ contains a real one.
    Extend the real embedding by complex linearity to $A\colon\ell_1(\mathbb C)\to X$, with $\|Ax\|\ge c\|x\|_1$ for real $x$ and some $c>0$.
    Applying this bound to $(z+\bar z)/2$ and $(z-\bar z)/(2i)$ gives
    $$
        \|Az\|+\|A\bar z\|\ge 2c\max\{\|\operatorname{Re}z\|_1,\|\operatorname{Im}z\|_1\}\ge c\|z\|_1 .
    $$
    Since $A$ cannot be bounded below on any tail, choose successive finitely supported unit vectors $z_n$ with $\|Az_n\|<c/2$.
    Disjointness gives $\|Az\|\le(c/2)\|z\|_1$ on their complex span.
    Hence $\|A\bar z\|\ge(c/2)\|z\|_1$ there.
    This contradicts our assumption since the closed complex span of the $\bar z_n$ is isometric to $\ell_1(\mathbb C)$.
\end{proof}

\section{Common fixed spaces and compressions}\label{sec:inter}

We turn to the proof of Theorem~\ref{mainP}.
Let $P_0$ be a projection as in the theorem.
It suffices to prove $(M)$, by Theorem~\ref{mainM}.
Given $x,y$ and $(z_n)$ as in \eqref{M}, apply Lemma~\ref{reduction} with $A=P_0$ to a separable set containing $x,y$, all $z_n$ and $\ker P_0$.
The restriction of $P_0$ has the same kernel and has norm one since its range is nonzero.
The sequence remains weakly null in the subspace by the Hahn--Banach theorem.

We may thus assume that $X$ is real, separable, infinite-dimensional, reflexive and almost transitive.
Let $k$ be the least positive finite rank of $I-A$ for a linear contraction $A$ on $X$.
Such ranks exist by hypothesis, and by Lemma~\ref{average} there is a contractive projection $P$ on $X$ with $\dim\ker P=k$.
This minimality will be used only on $X$, after the separable reduction.
For any operator $B$ on $X$ with $I-B$ of finite rank we have
\begin{equation}\label{constant}
    I-\widehat B=j(I-B)\pi,
\end{equation}
since $I-B$ takes weak ultralimits of bounded sequences to norm ultralimits.

On $Y$ consider the family of all linear contractions
$$
    \Q=\{Q\colon Y\to Y:\|Q\|\le1,\ \rank(I-Q)\le k\}.
$$
We impose no coordinate representation on $Q$.
By \eqref{constant}, $\widehat P\in\Q$ and $\widehat P$ annihilates $j(\ker P)$.
Since $\Q$ is invariant under conjugation by $\Gamma$, transitivity gives, for each $x\in Y$, a $Q\in\Q$ with $Qx=0$.

For $\xi\in Y$ define
\begin{equation}\label{intersection}
    E(\xi)=\bigcap_{\substack{Q\in\Q\\Q\xi=\xi}}\Fix Q,
    \qquad \Fix Q=\{u\in Y:Qu=u\}.
\end{equation}
These are closed linear subspaces and $E(0)=\{0\}$.
Clearly $\xi\in E(\xi)$, $E(t\xi)=E(\xi)$ for $t\ne0$, and $E(T\xi)=TE(\xi)$ for $T\in\Gamma$.
Moreover,
\begin{equation}\label{nested}
    u\in E(\xi)\quad\Longrightarrow\quad E(u)\subset E(\xi).
\end{equation}
Indeed, every member of $\Q$ fixing $\xi$ fixes $u$.
We first show how compression to a copy of $X$ acts on these spaces.

\begin{lemma}\label{compress}
    Let $R_T=T^{-1}RT$ for $T\in\Gamma$.
    If $Q\in\Q$ annihilates a nonzero vector of $\ker R_T$, then $Q$ fixes $R_TY$ pointwise.
    For every $\xi\in Y$ we have
    \begin{equation}\label{compressions}
        R_TE(\xi)\subseteq E(R_T\xi),\qquad
        \xi\in R_TY\ \Longrightarrow\ E(\xi)\subseteq R_TY .
    \end{equation}
    We also have $\|I-R\|\le1$.
\end{lemma}

\begin{proof}
    By conjugation take $T=I$.
    For $Q\in\Q$ the compression $A=\pi Qj$ is a contraction on $X$.
    Since $I-A=\pi(I-Q)j$ has rank at most $k$, \eqref{constant} gives
    $$
        \widehat A=I-R(I-Q)R\in\Q,\qquad
        \widehat A y=y\ \Longleftrightarrow\ QRy=Ry .
    $$
    Indeed, $QRy=Ry$ gives $\widehat A y=y$ directly.
    Conversely, if $\widehat A y=y$, then $RQRy=Ry$, so $R$ takes the midpoint of $Ry$ and $QRy$ to $Ry$.
    Hence
    $$
        \|Ry\|\le\left\|\frac{Ry+QRy}{2}\right\|\le\|Ry\|,
    $$
    and strict convexity gives $QRy=Ry$.

    If $0\ne r\in\ker Q\cap\ker R$, then $r=(I-Q)r$ belongs to $(I-Q)Y\cap\ker\pi$.
    Consequently
    $$
        \rank(I-A)\le\dim\pi((I-Q)Y)\le\rank(I-Q)-1<k .
    $$
    Minimality gives $A=I$, so the equivalence shows that $Q$ fixes $jX$ pointwise.

    If $u\in E(jx)$ and $r=u-Ru\ne0$, choose $Q\in\Q$ with $Qr=0$.
    It fixes $jx$ and $Ru$, hence also $u$ by \eqref{intersection}, a contradiction.

    If $Q\in\Q$ fixes $R\xi$, then $\widehat A$ fixes $\xi$ and hence all of $E(\xi)$, so $Q$ fixes $RE(\xi)$.
    Intersecting over these $Q$ gives $RE(\xi)\subseteq E(R\xi)$.
    Finally, given $y\in Y$, choose $Q\in\Q$ annihilating $Ry$.
    For the corresponding contraction $\widehat A$ we have $\widehat A y=y-Ry$.
    Taking norms gives $\|I-R\|\le1$, although $Q$ may depend on $y$.
\end{proof}

\section{A dimension bound}\label{sec:frame}

Apply Lemma~\ref{frame} with $m=k+2$ and any $a\in S_X$.
Fix the resulting $H$ and one projection $R_h$ for each $h\in S_H$.
Put $W=\spn\bigcup_{t\in S_H}E(t)$, where the span is algebraic.
For $x\in W$ let
$$
    N(x)=\{0\}\cup\{h\in H\setminus\{0\}:R_{h/\|h\|}x=0\}.
$$
For each fixed $h\in H$ the vectors $x\in W$ with $h\in N(x)$ form a linear subspace.
The next lemma gives linearity in the other variable as well.

\begin{lemma}\label{directions}
    Each $N(x)$ is a linear subspace of codimension at most $k$ in $H$.
    For $e\in S_H$ and $0\ne u\in E(e)$ we have $N(u)=e^\perp$ in $H$.
\end{lemma}

\begin{proof}
    Applying \eqref{compressions} with $T=T_h$ and using \eqref{frameidentity}, we obtain for $h,t\in S_H$
    $$
        R_h|_{E(h)}=I,\qquad R_h E(t)\subset E(\langle h,t\rangle h)\subset E(h).
    $$
    In particular, $R_hW\subset E(h)$ for each $h\in S_H$.
    Fix $0\ne x\in W$ and choose a single $Q\in\Q$ with $Qx=0$.
    If $R_hx=0$, Lemma~\ref{compress} shows that $Q$ fixes $R_hY$, hence $h$.
    Conversely, if $Qh=h$, then $y=R_hx\in E(h)$ is fixed by both $Q$ and $R_h$, so \eqref{fixJ} gives
    $$
        \|y\|^2=J_Y(y)(R_hx)=J_Y(y)(x)=J_Y(y)(Qx)=0.
    $$
    Thus $N(x)=H\cap\Fix Q=\ker((I-Q)|_H)$ has codimension at most $k$ in $H$, and $N(0)=H$.
    Finally, for $0\ne u\in E(e)$ we have $R_eu=u$ and $R_hu=0$ for every unit $h\perp e$, so $N(u)=e^\perp$.
\end{proof}

We shall vary a subspace $N(x)$ of least dimension to construct a linear injection of $E(e)$ into $N(x)^\perp$ for a unit vector $e\in N(x)$.

\begin{proposition}\label{bound}
    There is a positive integer $d\le k$ such that $\dim E(\xi)=d$ for every $\xi\ne0$.
    In particular,
    \begin{equation}\label{equalE}
        0\ne u\in E(\xi)\quad\Longrightarrow\quad E(u)=E(\xi).
    \end{equation}
\end{proposition}

\begin{proof}
    Choose $x\in W$ minimizing $\dim N(x)$ and put $D=N(x)$, $F=D^\perp$ in $H$.
    Thus $\dim F\le k$ and $\dim D\ge2$.
    For $y\in W_D=\spn\bigcup_{t\in S_D}E(t)$ we have $F\subset N(y)$ by Lemma~\ref{directions}.
    Any vector of $N(x+y)\cap F$ therefore belongs to $N(x)\cap F=\{0\}$.
    The orthogonal projection of $N(x+y)$ onto $D$ is injective, and it is surjective by minimality of $\dim D$.
    Thus $N(x+y)$ is the graph of a linear map $A_y\colon D\to F$,
    $$
        N(x+y)=\{h+A_yh:h\in D\}.
    $$
    In particular $A_0=0$.
    We have yet to determine how $A_y$ depends on $y$.
    For $h\in S_D$ we have
    $$
        R_h y=R_h z\quad\Longrightarrow\quad A_yh=A_zh\qquad(y,z\in W_D).
    $$
    Indeed, $N(y-z)$ then contains $h$ and $F$, and hence also $h+A_yh$.
    As this vector belongs to $N(x+y)$, it belongs to $N(x+z)$ as well.
    In particular $A_yh=A_{R_h y}h$ since $R_h y\in E(h)\subset W_D$ and $R_h^2=R_h$.

    For every $t\in S_D$ and $u\in E(t)$ we have
    $$
        A_u h=\langle h,t\rangle A_u t\qquad(h\in D).
    $$
    Indeed, $R_hu=0$ for $h\in S_D\cap t^\perp$, so $A_u h=A_0h=0$ on this set.
    Fix $e\in S_D$ and define $p\colon E(e)\to F$ by $p(u)=A_u e$.
    This map is injective, since $p(u)=p(v)$ implies $e+p(u)\in N(u-v)$, which for $u\ne v$ would give $e+p(u)\perp e$.
    If $h\in S_D$ is independent of $e$, then for $u\in E(e)$ and $w\in E(h)$ we have
    $$
        A_{u+w}=A_u+A_w .
    $$
    Indeed, $A_{u+w}$ agrees with $A_w$ on $D\cap e^\perp$ and with $A_u$ on $D\cap h^\perp$.
    On these hyperplanes $A_u$ and $A_w$, respectively, vanish, and the two distinct hyperplanes span $D$.

    We use this identity for two different directions to prove linearity of $p$ on $E(e)$.
    Since $\dim D\ge2$, for each $0\le s<1$ we can choose $h\in S_D$ with $\langle e,h\rangle^2=s$.
    Put $B_s=R_e R_h|_{E(e)}$ and $B_1=I$ on $E(e)$.
    These are contractions of $E(e)$ into itself.
    Given $u,v\in E(e)$, let $w=R_h v\in E(h)$.
    We have $R_e(u+w)=u+B_s v$ and $A_w h=A_v h$.
    Hence
    \begin{equation}\label{transport}
        \begin{aligned}
            p(u+B_s v)&=A_{u+w}e=p(u)+A_we\\
                      &=p(u)+\langle e,h\rangle A_wh=p(u)+s p(v).
        \end{aligned}
    \end{equation}
    Taking $u=0$ gives $p(B_s v)=s p(v)$.
    In particular $B_0=0$ and, by injectivity of $p$, the choice of $h$ does not affect $B_s$.
    By definition $p(B_1v)=p(v)$ as well.
    For $0\le s,t<1$ with $s+t\le1$, \eqref{transport} gives
    $$
        p(B_t v+B_s v)=(t+s)p(v)=p(B_{t+s}v).
    $$
    Injectivity gives $B_{t+s}=B_t+B_s$, which also holds if $s$ or $t$ equals $1$ since $B_0=0$.
    It follows that $B_s=sI$ for rational $s\in[0,1]$.
    For $0\le s\le1/n$ we have $n\|B_s\|=\|B_{ns}\|\le1$.
    This gives continuity at zero in operator norm and hence, by additivity, on $[0,1]$.
    We conclude that $B_s=sI$ throughout this interval.
    Now \eqref{transport} gives $p(u+s v)=p(u)+s p(v)$ for $0\le s<1$.
    Taking $s=1/2$ and replacing $v$ by $2v$, first with $u=0$, gives additivity.
    Together with homogeneity on $[0,1]$ this proves real linearity of $p$.
    Hence $\dim E(e)\le\dim F\le k$.
    Transitivity and equivariance give the same dimension for every nonzero vector, and \eqref{nested} yields \eqref{equalE}.
\end{proof}

\section{A maximum on a sphere}\label{sec:sphere}

The dimension bound allows us to study a differentiable function on $Y$ by restricting it to $E(ja)$ and one more direction, for each $a\in S_X$.

\begin{proposition}\label{maximum}
    Let $\Psi\colon Y\to\R$ be Fr\'echet differentiable and satisfy
    \begin{equation}\label{decrease}
        \Psi(Qw)\le\Psi(w)\qquad(Q\in\Q,\ w\in Y).
    \end{equation}
    Then $\Psi$ is constant on $jS_X$.
\end{proposition}

\begin{proof}
    Fix $v\in S_Y\cap\ker R$.
    For example, given an orthonormal basis $h,t$ of a plane from Lemma~\ref{frame}, take $v=T_h t$.
    Given $a\in S_X$, put $E_0=E(ja)\subset jX$ by Lemma~\ref{compress}.
    Write $\tau$ for the coefficient of $v$ on $Z=E_0\oplus\R v$.
    We compare $\Psi(ja)$ with $\Psi(v)$ by introducing a factor that also gives a zero at $-v$.
    By Proposition~\ref{bound} we can maximize $|G|$ on the compact sphere $S_Z$, where
    $$
        G(w)=(1+\tau(w))(\Psi(w)-\Psi(v)).
    $$
    Suppose the maximum is positive and attained at $w$.
    The only points of $S_Z$ killed by $R$ are $\pm v$, where $G$ vanishes.
    Hence $Rw\ne0$ and $\Psi(w)\ne\Psi(v)$.
    For $b\in Z$ differentiate $G((w+tb)/\|w+tb\|)$ at $t=0$.
    Since $G$ has a local extremum at $w$ on $S_Z$, we obtain $DG(w)b=\lambda J_Y(w)(b)$ with $\lambda=DG(w)w$.
    Expanding the derivative, we see that the functional
    $$
        f=(1+\tau(w))D\Psi(w)-\lambda J_Y(w)
        \quad\text{satisfies}\quad
        f|_Z=(\Psi(v)-\Psi(w))\tau .
    $$
    In particular $f\ne0$ and $f|_{E_0}=0$.

    If $Q\in\Q$ fixes $w$, then $\Psi-\Psi\circ Q$ has a minimum at $w$ by \eqref{decrease}.
    Hence $Q^*$ fixes $D\Psi(w)$ and $J_Y(w)$, and therefore $f$.
    By \eqref{fixJ}, $u=J_Y^{-1}(f)$ belongs to $E(w)$.
    Since $u\ne0$, \eqref{equalE} gives $E(u)=E(w)$, so $w\in E(u)$ as well.
    Applying \eqref{compressions} in both directions gives
    $$
        Ru\in E(Rw),\qquad Rw\in E(Ru).
    $$
    Since $Rw\in E_0$, \eqref{nested} yields $Ru\in E_0$.
    Thus $f(Ru)=0$ and
    $$
        J_Y(u)(u-Ru)=\|u\|^2,\qquad \|u-Ru\|\le\|u\|
    $$
    by Lemma~\ref{compress}.
    Strict convexity forces $u-Ru=u$, that is, $Ru=0$.
    This contradicts $0\ne Rw\in E(0)$.
    Thus $G(ja)=0$, which gives $\Psi(ja)=\Psi(v)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{mainP}]
    By the reduction in Section~\ref{sec:inter} and the equivalence in Section~\ref{sec:M}, it suffices to prove \eqref{radial}.

    Fix $z=[(z_n)]\in\ker\pi$ and put
    $$
        \Psi(w)=\lim_{\U}\tfrac12\|w+jz_n\|^2\qquad(w\in Y).
    $$
    We first justify differentiation under this scalar ultralimit.
    Write $F(b)=\tfrac12\|b\|^2$ on $Y$.
    By convexity and the triangle inequality,
    $$
        \begin{aligned}
            0&\le F(b+h)-F(b)-J_Y(b)(h)\\
             &\le F(b+h)+F(b-h)-2F(b)\\
             &\le \|b\|\bigl(\|b+h\|+\|b-h\|-2\|b\|\bigr)+\|h\|^2 .
        \end{aligned}
    $$
    On each annulus $\delta\le\|b\|\le M$ with $\delta>0$, uniform smoothness makes the last bound $o(\|h\|)$ uniformly in $b$.
    For $\|b\|<\delta$ it is at most $2\delta\|h\|+\|h\|^2$.
    Since $\delta$ is arbitrary, the remainder is uniform on every bounded set, in particular on $\{w+jz_n:n\in\N\}$.
    Hence $\Psi$ is Fr\'echet differentiable with
    $$
        D\Psi(w)h=\lim_{\U}J_Y(w+jz_n)(h),
    $$
    a bounded linear functional of $h$.

    Now fix $Q\in\Q$.
    For each $f\in Y^*$ we have $\lim_{\U}f(jz_n)=(j^*f)(\pi z)=0$.
    As $I-Q$ has finite rank, $\lim_{\U}\|(I-Q)jz_n\|=0$.
    It follows that
    $$
        \Psi(Qw)=\lim_{\U}\tfrac12\|Q(w+jz_n)\|^2\le\Psi(w).
    $$
    Proposition~\ref{maximum} shows that
    $$
        \Psi(jx)=\lim_{\U}\tfrac12\|x+z_n\|^2=\tfrac12\|jx+z\|^2
    $$
    is constant for $x\in S_X$.
    Replacing $z$ by $z/s$ and scaling gives \eqref{radial} for $\|x\|=\|y\|=s>0$.
    This proves $(M)$, and Theorem~\ref{mainM} completes the proof.
\end{proof}

We record the approximation result and the finite-rank reformulation.
The latter includes the reflexive case of \cite[Problem~5.4]{CFR} when the contraction is a surjective isometry, a case already covered by \cite{Tanaka}.

\begin{corollary}\label{variants}
    Let $X$ be a reflexive almost transitive Banach space.
    Each of the following conditions implies that $X$ is a Hilbert space.
    \begin{enumerate}
        \item There are projections $P_n$ on $X$ and an integer $k$ such that $\|P_n\|\to1$ and $1\le\dim\ker P_n\le k$ for all $n$.
        \item There is a contraction $A$ on $X$ with $0<\rank(I-A)<\infty$.
    \end{enumerate}
\end{corollary}

\begin{proof}
    We may assume that $X$ is infinite-dimensional.
    In the first case $P=[(P_n)]$ is a projection of norm one on $Y=X^{\U}$, since $\|P\|\le\lim_{\U}\|P_n\|=1$ and $P$ fixes classes of unit vectors in the ranges of $P_n$.
    Choosing unit vectors in $\ker P_n$ gives a unit vector in $\ker P$.
    Each member of $\ker P$ has a representative in these kernels, since $[(x_n)]=[((I-P_n)x_n)]$ whenever $[(P_n x_n)]=0$.
    Given $k+1$ such representatives, at each coordinate choose a Euclidean unit vector of coefficients giving a linear dependence.
    The ultralimit of the coefficient vectors is a unit vector by compactness, and replacing the coefficients by their limits preserves the dependence in $Y$ since the representatives are bounded.
    Thus $1\le\dim\ker P\le k$.
    The space $Y$ is reflexive and transitive, so Theorem~\ref{mainP} applies to $Y$, and its closed subspace $jX$ is a Hilbert space.

    In the second case Lemma~\ref{average} applied to $A$ gives a projection of norm one with kernel $(I-A)X$, and Theorem~\ref{mainP} applies.
\end{proof}

\section{The adjoint action and reflexivity}\label{sec:dual}

We now drop reflexivity and assume that $X$ is separable.
In the nonreflexive case we combine extreme roughness of the norm with \eqref{adjAT} to obtain a diameter two property on the dual sphere.
For transitive norms \eqref{adjAT} is automatic.

\begin{lemma}\label{transadj}
    If $X$ is separable and transitive, then \eqref{adjAT} holds.
\end{lemma}

\begin{proof}
    There is a smooth point by separability, so every point of the sphere is smooth by transitivity.
    See also Ferenczi and Rosendal \cite[Lemma~8]{FRs}.
    Consequently all norm-attaining unit functionals belong to a single adjoint orbit.
    By the Bishop--Phelps theorem they are norm dense in the dual sphere.
    Approximating both the initial and the target functional by such functionals and using that the adjoint maps are isometries proves \eqref{adjAT}.
\end{proof}

\begin{proposition}\label{diametral}
    Suppose that $X$ is separable, almost transitive and nonreflexive, and that \eqref{adjAT} holds.
    For every $f\in S_{X^*}$ there is a sequence $(f_n)$ in $S_{X^*}$ such that
    \begin{equation}\label{starstar}
        f_n\xrightarrow{w^*}f,\qquad \|f_n-f\|\to2.
    \end{equation}
    Consequently, if $T=I-K$ with $K$ compact, then
    \begin{equation}\label{compactdefect}
        2\le\|T\|+\|T^*f\|\qquad(f\in S_{X^*}).
    \end{equation}
\end{proposition}

Since the weak$^*$ topology of $B_{X^*}$ is metrizable, \eqref{starstar} for all $f\in S_{X^*}$ is equivalent to the weak$^*$ diametral diameter two property of $X^*$ studied by Becerra Guerrero, L\'opez-P\'erez and Rueda Zoca \cite[Corollary~2.6]{BLR}.
Indeed, the nets in the dual ball in that characterization can be replaced by sequences, whose norms tend to one and which can therefore be normalized.
For $Kx=f(x)e$ with $f(e)=\|e\|=\|f\|=1$, the estimate \eqref{compactdefect} gives $\|I-K\|=2$, which also follows from \cite[Proposition~2.10]{BLR}.

\begin{proof}[Proof of Proposition~\ref{diametral}]
    Let $S=S_{X^*}$ and let $d$ metrize the weak$^*$ topology of $B_{X^*}$.
    By Mazur's differentiability theorem take a smooth $x\in S_X$ with norming functional $p$.
    By extreme roughness \cite[Theorem~1]{BR} choose nonzero $h_n\to0$ and norming functionals $g_n^\pm\in S$ for $x\pm h_n$ such that
    $$
        2\ge\|g_n^+-g_n^-\|\ge
        \frac{\|x+h_n\|+\|x-h_n\|-2}{\|h_n\|}\to2 .
    $$
    The second inequality follows by evaluating $g_n^+-g_n^-$ at $h_n/\|h_n\|$.
    Both sequences converge weak$^*$ to $p$, since every cluster point takes the value one at $x$.
    Thus every weak$^*$ neighborhood of $p$ in $S$ has diameter two.
    The same holds on its adjoint orbit, which is norm dense by \eqref{adjAT}.

    Consequently, for each $m\in\N$ the set
    $$
        \{f\in S:\exists g\in S,\ d(f,g)<1/m,\ \|f-g\|>2-1/m\}
    $$
    is dense in $S$ for the weak$^*$ topology, by considering open sets of $d$-diameter less than $1/m$.
    It is open by lower semicontinuity of the norm.
    As $S$ is a $G_\delta$ subset of the compact metric dual ball, Baire's theorem gives a point satisfying \eqref{starstar}.
    The same holds on its adjoint orbit.
    Given $f\in S$, take orbit points $p_m\to f$ in norm by \eqref{adjAT}.
    Choosing $f_m\in S$ with $d(p_m,f_m)<1/m$ and $\|p_m-f_m\|>2-1/m$ proves \eqref{starstar} at $f$.

    Finally, boundedness and weak$^*$ convergence give uniform convergence on the compact closure of $K(B_X)$, by approximation with finite nets.
    Hence
    $$
        \|f_n-f\|\le \|T^*f_n\|+\|T^*f\|+\|K^*(f_n-f)\|
        \le \|T\|+\|T^*f\|+o(1).
    $$
    This proves \eqref{compactdefect}.
\end{proof}

\begin{corollary}\label{power}
    Let $X$ be separable and almost transitive and suppose that \eqref{adjAT} holds.
    Each of the following conditions implies reflexivity.
    \begin{enumerate}
        \item There exists an operator $T$ such that $I-T$ is compact, $\|T\|<2$ and $\ker T^*\ne\{0\}$.
        \item There exists an operator $A\ne I$ such that $I-A$ is compact and $\sup_{j\ge0}\|A^j\|<2$.
    \end{enumerate}
    In particular, a nonidentity linear contraction differing from the identity by a compact operator suffices.
\end{corollary}

\begin{proof}
    Suppose that $X$ is nonreflexive.
    In the first case apply \eqref{compactdefect} to a unit functional in $\ker T^*$.
    In the second, choose $g\in X^*$ so that $f=(I-A^*)g$ has norm one.
    For $T_n=n^{-1}\sum_{j=0}^{n-1}A^j$ we have $I-T_n$ compact, $\sup_n\|T_n\|<2$ and
    $$
        T_n^*f=\frac{g-(A^*)^ng}{n}\to0 .
    $$
    Again this contradicts \eqref{compactdefect}.
\end{proof}

By Lemma~\ref{transadj}, Corollary~\ref{power} applies in particular to every separable transitive space.

\begin{proof}[Proof of Theorem~\ref{mainD}]
    By Lemma~\ref{transadj} it suffices to assume almost transitivity of both actions.
    Choose $n$ such that $\|P_n\|<2$.
    The operator $I-P_n$ has finite rank, and $\ker P_n^*\ne\{0\}$ since the range of $P_n$ is closed and proper.
    Thus Corollary~\ref{power}(1) gives reflexivity.
    Corollary~\ref{variants}(1) now applies to the whole sequence.
\end{proof}

If $X$ is separable and both actions are almost transitive, a contraction $A$ with $0<\rank(I-A)<\infty$ also gives the Hilbert space conclusion by Corollaries~\ref{power}(2) and~\ref{variants}(2).

For Problem~5.5 of \cite{CFR} the remaining issue in our approach is whether the existence of the projection forces reflexivity under almost transitivity alone.
For Question~5.13 our argument leaves open the case in which $X$ contains an isomorphic copy of $\ell_1$.

\end{document}